\ifdefined\pdftrailerid\pdftrailerid{}\fi
\documentclass[11pt]{article}
\usepackage[T1]{fontenc}
\IfFileExists{lmodern.sty}{\usepackage{lmodern}}{}
\usepackage{amsmath,amssymb,amsthm,mathtools,booktabs,microtype}
\usepackage[margin=1.04in]{geometry}
\usepackage{graphicx}
\usepackage[hidelinks]{hyperref}
\newcommand{\platecaption}[1]{\caption{\small #1}}
\hypersetup{pdftitle={Entropy saddles at fixed scalar fluctuations and response},pdfauthor={Mark Gladden - Astra 6.2}}
\newtheorem{theorem}{Theorem}[section]\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newcommand{\E}{\mathbb E}
\newcommand{\ip}[2]{\langle #1,#2\rangle}
\newcommand{\grad}{\nabla}\newcommand{\tr}{\operatorname{tr}}\newcommand{\sg}{\sigma_{\rm G}}
\newcommand{\ee}{e_1}\newcommand{\eps}{\varepsilon}\newcommand{\HH}{\mathcal H}
\newcommand{\dd}{\mathrm d}\newcommand{\sym}{\operatorname{sym}}
\newcommand{\cre}{a_0^\ast}\newcommand{\ann}{a_0}\newcommand{\num}{\mathcal N}
\newcommand{\HS}{H^1(\mu)}
\allowdisplaybreaks[1]
\title{Entropy saddles at fixed scalar fluctuations and response}
\author{Mark Gladden - Astra 6.2\\[2pt]\small EQP.ai research laboratory}
\date{}
\begin{document}
\maketitle
\begin{abstract}
A scalar coordinate of a thermal diffusion can be monitored in stationarity and perturbed by a calibrated force. Consider a stable, irreversible planar Ornstein--Uhlenbeck process with unit diffusion and time-reversal-even coordinates. If its state is observable from the chosen scalar coordinate, we construct two families of smooth planar diffusions with exactly its scalar covariance and linear response at every lag. One has less entropy production than any compatible finite-dimensional thermal Ornstein--Uhlenbeck model; the other has more than the planar reference. Neither the measured coordinate, the force nor the physical noise changes. The second variation of entropy along hidden-coordinate deformations separates by Gaussian Hermite degree. Two coupled modes give a negative direction at high degree, while a single mode gives a positive one. A common spatial cutoff followed by stationary normalization realizes the signs at nonzero amplitude and gives negative subspaces of arbitrarily large dimension. A two-pole example has exact rational curvature certificates, but no numerical finite-amplitude entropy gap or sharp nonlinear minimum is asserted.
\end{abstract}

\section{What can a single force experiment certify?}

Consider a probe with unit diffusivity. It fluctuates along a visible coordinate
$x$ and can be pushed by a small known force along the same axis. Suppose its
equilibrium status is in doubt, but both the stationary autocovariance and the
linear response to this push are known without error. For instance, let their
one-sided Laplace transforms be
\begin{equation}
 \widehat K(s)=\frac{(5/2)s+4}{s^2+2s+1/2},\qquad
 \widehat R(s)=\frac{s+1}{s^2+2s+1/2}. \label{eq:bench}
\end{equation}
Among finite-dimensional thermal linear diffusions these observations require
an entropy production rate of at least $1/8$. Two coordinates suffice to attain
this rate. We will exhibit smooth deformations of this two-coordinate diffusion
that leave both functions unchanged and lower its entropy production. The same
phenomenon occurs at every irreversible planar model in the class below that is observable from $x$: distinct initial states yield distinct scalar mean trajectories under the unforced drift.

Temperature, the Boltzmann constant and the physical diffusivity in the plane
are normalized to one. Every variable is even under time reversal. Write
\begin{equation}
 A=\begin{pmatrix}a&-b\\-c&d\end{pmatrix},\quad
 a+d>0,\quad ad-bc>0,\qquad AC+CA^T=2I. \label{eq:A}
\end{equation}
The reference process has drift $-AX$, invariant law $\mu=N(0,C)$,
observed coordinate $x=X_1$, and force $\ee f(t)$. In particular
\begin{equation}
 K(t)=\ee^Te^{-At}C\ee,\qquad R(t)=\ee^Te^{-At}\ee,\qquad t\ge0 .
 \label{eq:data}
\end{equation}
Here $R$ is the causal convolution kernel for the first variation of the
observed mean starting from the unforced stationary law. For a smooth
stationary unit-diffusion model with invariant density $\rho$ and drift $F$,
the full entropy production rate is
$\sigma=\int |F-\grad\log\rho|^2\rho$. This equals the stationary relative-entropy rate between the forward path law and its time reversal with all coordinates even. Harada and Sasa's fluctuation--response identity measures the heat flow into the bath through an observed coordinate~\cite{haradasasa}; this need not bound the total from below. In a thermal OU comparison of arbitrary finite
dimension we allow a constant positive diffusion matrix $D$, observation
$g^TX$, and the conjugate drift perturbation $Dg f$.

For $b\ne0$ the thermal Gaussian completion theorem~\cite[Thms.~20, 24 and Cor.~26]{eve} identifies the planar reference as a minimizer over all finite-dimensional thermal OU comparisons realizing \eqref{eq:data}. Section~\ref{sec:gauss} evaluates its rate $\sg=(b-c)^2/(a+d)$. Our result concerns what happens when the physical drift may instead be nonlinear.

\begin{theorem}[Exact-data saddle]\label{thm:main}
Suppose \eqref{eq:A} holds, $b\ne0$ and $b\ne c$. There are $C^2$ parameter curves of smooth stationary
ergodic planar diffusions preserving \eqref{eq:data}, with the same physical
coordinate $x$, force $\ee f$ and unit diffusion. Along one such curve
$\sigma<\sg$ at every sufficiently small nonzero parameter. Along another
$\sigma>\sg$ there. Within the even compactly supported hidden-map
deformations with the affine corrections specified in Section~\ref{sec:family},
the first variation vanishes and the constrained Hessian has infinite negative
index.
\end{theorem}

The hypotheses have physical content. If $b=0$, $x$ is an autonomous
reversible OU process and already has a zero-cost completion. If $b=c$, the
planar process itself is reversible. The theorem specifies neither higher
stationary correlations of the output nor its response beyond linear order.
It does not compare completions of an entire controlled Gaussian channel.

Figure~\ref{fig:kernels} shows the two functions of time that remain fixed in
the experiment of \eqref{eq:bench}. A difference between their normalized shapes is not an equilibrium test: the equilibrium relation in these units is $R(t)=-K'(t)$ for $t>0$.

\begin{figure}[htbp]
\centering\includegraphics[width=.98\linewidth]{figures/matched-kernels.pdf}
\platecaption{\textbf{One port, two fixed curves.} For the two-pole example,
the normalized covariance and response are mixtures of the same slow and
fast exponentials, with decay rates $1-1/\sqrt2$ and $1+1/\sqrt2$.
Panel B gives their weights (rounded). The curves are analytic evaluations of
\eqref{eq:bench}, not simulations or fits. Each curve is shared by the
Gaussian reference and its exactly normalized perturbations; the covariance amplitude at zero, not just its normalized shape, is preserved.}\label{fig:kernels}
\end{figure}

The proof proceeds in three steps. In auxiliary coordinates the drift can be
kept linear, so two stationary scalar constraints imply equality of two
\emph{functions} of time. The entropy must nevertheless be differentiated
in the physical Euclidean metric. Its Hessian separates into finite Hermite
blocks once the change in the invariant law is included. A limit within these
blocks gives strict signs before any cutoffs are applied.

\paragraph{Relation to earlier work.}
Skinner and Dunkel~\cite{skinner} minimize dissipation over models consistent
with partially observed transition statistics. Lucente et al.~\cite{lucente}
explain why a passive scalar Gaussian record by itself cannot identify
irreversibility. Rodgers~\cite{rodgers} finds an exact OU minimum for a family of passive scalar spectra. Here the conjugate mechanical response is also held fixed. Eliminating hidden bath coordinates can change the
thermodynamic quantity assigned to the observed dynamics
\cite{busiello}; here we always compute the total physical production.
Dechant's finite-frequency inequality can be saturated by appropriate observables
or forces in a linear model~\cite{dechant}. This is different from a hidden
completion minimum. For example the scalar ratio in our normalization is
$|\widehat R(i\omega)|^2/S_x(\omega)
=(\omega^2+d^2)/[2(\omega^2+d^2+b^2)]<1/2$ for $b\ne0$, by multiplication of
the first row of $(A+i\omega I)^{-1}$ by its conjugate transpose.
The strict comparison here is between different microscopic models with the same
specified one-port kernels, not between different estimators for a fixed model.
An earlier planar construction~\cite[Thm.~2]{fixedcorr} keeps the full covariance
and linear drift of one OU process while lowering its entropy production
through state-dependent diffusion. Here we fix the scalar covariance and
response on the same Euclidean plane, with unit diffusion and the same
physical force $\ee f$ throughout.

\section{The Gaussian comparison}\label{sec:gauss}

Theorem~20 of \cite{eve} describes the admissible covariances for a minimal realization of the joint covariance and conjugate-response kernels. Its Theorem~24 reduces any finite-dimensional thermal OU source to a minimal one without increasing entropy; Corollary~26 identifies the minimal source's rate when the first two observability rows have full rank. Here those rows are $(1,0)$ and $(a,-b)$, so this is exactly the case $b\ne0$. We give the planar specialization and its explicit rate below. Classical stochastic realization with an exogenous input~\cite{katayama} does not itself enforce the thermal force column.

In arbitrary dimension write the drift matrix as $B$,
the stationary covariance as $S$, and $p=Sg$, $u=Dg$. The joint transfer row
has realization $(g^T,B,[u,p])$. A projection which applies the same linear map
at each time commutes with path reversal. Relative-entropy data processing
therefore bounds the entropy rate of its stationary marginal by that of the
original process.

First quotient by $\bigcap_{k\ge0}\ker(g^TB^k)$. This subspace is invariant
under $B$. The quotient process is autonomous and its projected diffusion,
covariance, output and input obey the same thermal relation. In detail, if the
quotient matrix is $T$ and $g=T^Tg'$, then $Tu=TDT^T g'$. Next restrict to
the joint reachable subspace
$W=\mathrm{span}\{B^ku,B^kp:k\ge0\}$ of the observable quotient. In coordinates
$(w,z)$ adapted to $W$, the lower-left block of $B$ is zero, and both $u_z,p_z$
vanish. Set $\widetilde w=w-S_{wz}S_{zz}^{-1}z$. Then
$\operatorname{Cov}(\widetilde w,z)=0$; $p_z=0$ implies that the output is
$g_w^T\widetilde w$. The $z$ equation is autonomous. Thus
$\operatorname{Cov}(z_t,\widetilde w_0)=0$ for $t\ge0$, and
$\operatorname{Cov}(\widetilde w_t,\widetilde w_0)=
 e^{-B_{ww}t}\operatorname{Var}(\widetilde w_0)$.
This mean-zero Gaussian marginal has the same covariance at all pairs of times as a stationary OU process: with $S'=\operatorname{Var}(\widetilde w_0)$, its diffusion is $D'=(B_{ww}S'+S'B_{ww}^T)/2$, also the positive projected quadratic variation. Thus the two path laws agree. Writing $T'(w,z)=\widetilde w$, one has $g=T'^Tg_w$, $T'u=D'g_w$ and $T'p=S'g_w$. Since $u_z=0$, forcing changes the mean of $\widetilde w$ through $T'u$ but not the mean of $z$. This second projection also cannot increase
production, although $\widetilde w$ need not have autonomous full-state drift.

The resulting joint realization is reachable and observable. Two such
realizations of the same row are similar: map each input Krylov vector
$B^k u$ or $B^k p$ to its counterpart; equality of all transfer moments and
observability identify the same linear relations, and reachability makes the
map onto. Consequently it suffices to find the admissible covariances in one
minimal realization.

For \eqref{eq:A} observability is equivalent to $b\ne0$. If $c\ne0$ the
force alone reaches two dimensions. If $c=0$, the off-diagonal Lyapunov
equation forbids $C_{xy}=0$ when $b\ne0$, so $C\ee$ supplies the missing
direction. In these minimal coordinates a candidate covariance $S$ must
satisfy $S\ee=C\ee$ and $(AS+SA^T)\ee/2=\ee$. The first constraint fixes
$S_{xx},S_{xy}$, and the second component of the second constraint fixes
$S_{yy}$ with coefficient $-b/2$. Thus $S=C$ and the diffusion is $I$.
Write
\begin{equation}
 j=\frac{c-b}{a+d},\quad \delta=\det C,\quad
 AC=I+\begin{pmatrix}0&j\\-j&0\end{pmatrix}.
 \label{eq:current}
\end{equation}
Indeed $AC-I$ is skew and the symmetry of $A^{-1}(AC)$ fixes its sole entry.
The centered Gaussian score is $-C^{-1}X$, so
$\sg=j^2\tr C^{-1}=j^2(a+d)$, as claimed. The trace identity follows by
multiplying the Lyapunov equation by $C^{-1}$ and taking traces.

\section{A family with exactly the prescribed kernels}\label{sec:family}

Write $M(x,y)=-ax+by$, $N(x,y)=cx-dy$, and $L=M\partial_x+N\partial_y+\Delta$.
Use $(x,z)$ for physical coordinates and introduce $y=h(x,z)$ for the
auxiliary hidden variable. Choose a smooth compactly supported $\phi$ with
$\phi(-x,-z)=\phi(x,z)$ and put
\begin{align}
 h&=\ell z+mx+\eps\phi,\qquad F_x=M(x,h),\notag\\
 F_z&=\{N(x,h)-h_xM(x,h)-\Delta h\}/h_z . \label{eq:map}
\end{align}
When $(\eps,\ell,m)$ is near $(0,1,0)$, $h_z$ stays bounded away from zero.
The map is globally invertible since in each vertical fiber it is increasing
and affine at infinity. In the \emph{physical} system the force still acts
as $\ee f$ and the noise is $\sqrt2\,\dd W$. By It\^o's formula $(x,y)$ has
unforced drift $(M,N)$, diffusion matrix and force column
\begin{equation}
 D_h=\begin{pmatrix}1&h_x\\h_x&h_x^2+h_z^2\end{pmatrix},\qquad
 u_h=(1,h_x)^T. \label{eq:Dh}
\end{equation}
All derivatives here are physical derivatives evaluated at the preimage. Equation~\eqref{eq:Dh} is not a change of physical noise: for each $h$ we prescribe a new drift in the same flat $(x,z)$ plane. Merely reparametrizing a single diffusion would not change its path entropy.

\begin{lemma}[Stationary normalization]\label{lem:norm}
For each fixed such $\phi$ there exist $C^2$ functions $\ell,m$, starting
at $1,0$, so that, in the actual unforced invariant law,
\begin{equation}
 \E_\eps h_x=0,\qquad \E_\eps(h_x^2+h_z^2)=1 . \label{eq:constraints}
\end{equation}
The laws are smooth, positive and unique, with all polynomial moments.
The same conclusion holds with $\eps\phi$ replaced by a finite sum of
independently parametrized compactly supported smooth functions.
\end{lemma}
\begin{proof}
Outside the fixed support the physical drift is the pullback of $-A$ by the
invertible affine-linear hidden map, hence is stable linear there. Inside it
the drift and its spatial derivatives are smooth and bounded. The physical
SDE has globally Lipschitz coefficients, nonexplosive and uniformly
elliptic. A positive quadratic Lyapunov function for the linear drift outside
the compact set, and its exponential with sufficiently small exponent, give
recurrence and an exponential quadratic moment in stationarity. Smooth
ellipticity and irreducibility imply uniqueness and positivity.

For a general framework for stationary response see Hairer and Majda~\cite{hairer}.
Here are details justifying differentiation of the stationary expectations,
which cannot simply be frozen at their Gaussian values. Work at the baseline
Gaussian measure $\mu$, in $\HS$, and let $V$ be its mean-zero subspace.
The stationary adjoint of $L$ in $L^2(\mu)$ is denoted by $L^R$.
The real part of the form of $-L^R$ on $V$ is $\|\grad v\|_2^2$, coercive
by Gaussian Poincar\'e. The full form is bounded since
$\||X|v\|_2\le C_1\|v\|_{H^1(\mu)}$, by Gaussian integration by parts.
The physical drift difference $B=F-(-AX)$ is a small linear map plus a
small compact smooth term, with coefficients $C^2$ in the parameters.
Thus $(v,w)\mapsto\int v B\cdot\grad w\,\dd\mu$ has small form norm,
since $\|Bv\|_2\le\eta\|v\|_{H^1(\mu)}$ with $\eta\to0$. Lax--Milgram
and inversion of a small bounded perturbation give a unique $u\in V$ with
\[
 L^R u+(B\cdot\grad)^*(1+u)=0,\qquad \|u\|_{H^1(\mu)}=O(\eta).
\]
Here the adjoint is a form adjoint and the equation also holds against
constants. The inverse and $u$ are $C^2$ in the finite parameters.
For completeness, $v=(1+u)_-$ is supported on a set of $\mu$-measure
at most $\|u\|_2^2$. Poincar\'e and Cauchy--Schwarz yield
$(1-\mu(\mathrm{supp}_0 v))\|v\|_2^2\le\|C\|\|\grad v\|_2^2$,
where $\mathrm{supp}_0 v=\{v\ne0\}$. Testing with $v$ therefore bounds
$\|\grad v\|_2^2$ by $\eta\|v\|_{H^1}\|\grad v\|_2$: the antisymmetric
OU part contributes zero, by the Sobolev chain rule and invariance of
$\mu$. For small parameters $v=0$. Hence $(1+u)\mu$ is a stationary
probability, and uniqueness identifies it with the invariant law above.
All expectations in \eqref{eq:constraints} are $C^2$ by this representation.

At $\eps=0$ the constraint residual is identically $(m,\ell^2+m^2-1)$.
Its derivative in $(m,\ell)$ at the origin of the deformation is
$\operatorname{diag}(1,2)$, so the implicit function theorem enforces both
constraints exactly. Evenness and the centered Gaussian base law give
$m'(0)=\ell'(0)=0$. The same two-by-two derivative works for any fixed
finite collection of tangents.
\end{proof}

Write $Y=(x,h(x,z))^T$. In stationarity $\E_\eps Y=0$ by stability of $A$. Applying It\^o's formula to $YY^T$ gives $AC_h+C_hA^T=2\E_\eps D_h=2I$, so $C_h=C$. Since $\E[Y_t\mid Y_0]=e^{-At}Y_0$, the cross-time covariance is exactly $e^{-At}C$. No Gaussianity of the auxiliary law is required. For a
bounded input $\tau f$ on a finite interval, variation of constants for the
auxiliary mean gives the convolution of $e^{-At}$ with
$\tau f(t)(1,\E_{\tau f}h_x)^T$. Synchronous coupling of the physical
globally Lipschitz equations gives an $O(|\tau|)$ change in the expectation
of the bounded Lipschitz $h_x$ there. By \eqref{eq:constraints} the first
derivative of the measured mean therefore has exactly kernel $R$ in
\eqref{eq:data}. The term involving the perturbed expectation and the input
is of second order, not part of that kernel.

\section{Second variation in physical coordinates}\label{sec:hess}

In computations at $\eps=0$ we call the second physical coordinate $y$,
since it then equals $z$. Set $D_i=\partial_i$ and
$D_i^*=-\partial_i-\partial_i\log p$, where $p$ is the density of $\mu$.
All norms and pairings without subscripts use $\mu$. Let
\[
 U=\E N^2=d+cj,\quad V=\E MN=-b-aj,\quad
 W=2N-\partial_y\log p .
\]
The identities follow from \eqref{eq:current}, which also gives
$\E Nx=j$, $\E Ny=-1$. In a product of operators, $N$ and $W$ denote
multiplication by these linear functions.

\begin{proposition}[Normalized physical quadratic form]\label{prop:h}
For the family of Lemma~\ref{lem:norm},
$\sigma(\eps)=\sg+\eps^2\HH(\phi)+o(\eps^2)$.
Here $\HH$ is the quadratic coefficient, one half of the second derivative. Let $q$ be the unique centered solution of
\begin{equation}
 L^R q=-g_\phi,\qquad
 g_\phi=bD_x^*\phi-D_y^*(d+L)\phi . \label{eq:poisson}
\end{equation}
Then
\begin{align}
 \HH(\phi)={}&\|L\phi\|^2+2d\ip{\phi}{L\phi}
   +\ip{W D_y\phi}{L\phi}
   +\ip{W\phi}{(d D_y-b D_x)\phi} \notag\\
 &+U\|\grad\phi\|^2+\ip{G\phi}{q},\qquad
 G=-2NL-D_yL+(b+2V)D_x+(-d+2U)D_y. \label{eq:hess}
\end{align}
\end{proposition}
\begin{proof}
Write $\ell=1+\alpha\eps^2+o(\eps^2)$, $m=\beta\eps^2+o(\eps^2)$ and
$\rho_\eps=p(1+\eps q+o(\eps))$ in the weighted space used above.
Expanding the physical drift $F=(M,N)+\eps B_1+\eps^2 B_2+o(\eps^2)$ gives
\begin{align*}
 B_1&=(b\phi,-d\phi-L\phi),\quad h_2=\alpha y+\beta x,\\
 B_{2,x}&=b h_2,\qquad
 B_{2,z}=-d h_2-\beta M-\alpha N
       +\phi(d\phi_y-b\phi_x)+\phi_y L\phi.
\end{align*}
Linearizing the stationary adjoint equation with this $B_1$ yields
\eqref{eq:poisson}. Expanding the two stationary constraints, \emph{including}
their change of measure, gives
\begin{equation}
 \beta=-\ip{\phi_x}{q},\qquad
 \alpha=-\ip{\phi_y}{q}-\tfrac12\|\grad\phi\|^2 .
 \label{eq:affine}
\end{equation}
In particular the second drift's linear part in its $z$ component is
$[(a-d)\beta-c\alpha]x-b\beta y$, even when $a\ne d$.

We use the physical identity $\sigma=\E_\eps(|F|^2+\operatorname{div}F)$.
To justify it here, the stationary current $F\rho-\grad\rho$ is divergence
free. Here and in the finite-moment example below the following cutoff argument justifies the identity. Put $T_m(r)=\max(-m,\min(m,\log r))$. Test stationarity with $\chi_R T_m(\rho)$, where $\chi_R$ is a smooth cutoff on radius $R$, equal to one on radius $R/2$, with derivatives of orders one and two bounded by $O(R^{-1})$ and $O(R^{-2})$. In the boundary term containing $T_m(\rho)\grad\rho$, integrate the gradient of $\int_0^\rho T_m(r)\,\dd r$ by parts; the primitive is bounded by $m\rho$ in absolute value. The drift boundary term vanishes since $\E|F|<\infty$. The remaining balance on $e^{-m}<\rho<e^m$ bounds the Fisher integral there by $\E|F|^2$ by Cauchy--Schwarz (apply the bound with $\chi_R$ before letting $R$ grow). Letting $m$ increase gives finite Fisher information, then $\int|\grad\log\rho|^2\rho=\int F\cdot\grad\rho=-\E\operatorname{div}F$. The last integration by parts uses the same spatial cutoff and the integrable divergence of the drifts considered here.

The auxiliary quadratic expectation $\E_\eps[M(x,h)^2+N(x,h)^2]$ is
constant by \eqref{eq:constraints}. Subtract this expression before
differentiating and add the constant $a+d$ to the integrand, so its
zero-order term vanishes identically. Its first-order coefficient is
\[
 G_1\phi=-2N L\phi + b\phi_x-d\phi_y-D_y L\phi .
\]
This is odd for even $\phi$. For the second-order coefficient the squared
first drift minus squared first auxiliary drift contributes
$\|L\phi\|^2+2d\ip{\phi}{L\phi}$. The nonlinear part of $B_{2,z}$
and its divergence contribute $\ip{W}{\phi(d\phi_y-b\phi_x)+\phi_y L\phi}$
by integration by parts. The affine remainder has expectation
$-2V\beta-2U\alpha$: the expected divergence of $B_2$'s linear part
is zero. Finally the product of the first integrand and density coefficients
gives $\ip{G_1\phi}{q}$. Substitution of \eqref{eq:affine} proves
\eqref{eq:hess}. On a fixed cutoff all inverted denominators in
\eqref{eq:map} are uniformly bounded away from zero. The differentiated
integrands have at most polynomial growth uniformly locally in the
parameters, which justifies pairing their expansions with the
weighted density expansion.
\end{proof}

\section{Orthogonality of unequal Hermite degrees}\label{sec:block}

Denote by $\mathcal C_n$ the $n$th homogeneous Gaussian chaos (degree $n$
Wick polynomials) under $\mu$. The OU generator and its adjoint preserve
each $\mathcal C_n$. This follows, for example, by applying $L$ to the
Wick exponential $\exp(t^TX-t^TCt/2)$ and using \eqref{eq:A} to write
the result as a linear combination of $t_i\partial_{t_j}$ of that
exponential. Derivatives lower degrees by one and their Gaussian adjoints
raise by one. Thus for $\phi\in\mathcal C_n$, $g_\phi$ and $q_\phi$ in
\eqref{eq:poisson} lie in $\mathcal C_{n+1}$. In this section $\HH$ denotes the polynomial extension of the expression in \eqref{eq:hess}. The physical proof uses only even degrees, and only after cutting off their polynomials. We do not assume arbitrary odd deformations satisfy the same normalization expansion.

Write $+$ and $-$ for the raising and lowering parts of multiplication by
a linear function. The Wick rule and covariances with $x,y$ give
\begin{equation}
 N_+=jD_x^*-D_y^*,\quad W_+=2jD_x^*-D_y^*,\quad W_-=2jD_x-D_y .
\end{equation}
For example multiplication by $N$ is $\sum_i\E[NX_i](D_i+D_i^*)$.
Collect the lowering terms of $G$ to obtain
\[
 G_-=-W_-L+(-b-2aj)D_x+(d+2cj)D_y.
\]
The commutator of $L^R$ with $W_+$ is
$(-b-2aj)D_x^*+(d+2cj)D_y^*$, as follows by taking adjoints of
$[W_-,L]$ and differentiating the linear drift. Hence
\begin{equation}
 G_-^*=-W_+ L^R . \label{eq:cancel}
\end{equation}

\begin{lemma}\label{lem:block}
The polarization of $\HH$ between different homogeneous degrees is zero.
For $\phi\in\mathcal C_n$ its diagonal block is the form
\begin{align}
 H_n(\phi)={}&\|L\phi\|^2+2d\ip{\phi}{L\phi}
  +\ip{W_+D_y\phi}{L\phi}+\ip{W_-\phi}{(dD_y-bD_x)\phi}\notag\\
 &+U\|\grad\phi\|^2+\ip{-2N_+L\phi}{q_\phi}. \label{eq:block}
\end{align}
\end{lemma}
\begin{proof}
Only a difference of two degrees could couple. For $\phi\in\mathcal C_n$
and $\psi\in\mathcal C_{n+2}$, the cross term from the direct pairings in
\eqref{eq:hess} is
\[
 \ip{\psi}{D_y^*W_+L\phi+(dD_y^*-bD_x^*)W_+\phi}.
\]
The only density cross term is $\ip{G_-\psi}{q_\phi}
=\ip{\psi}{W_+g_\phi}$ by \eqref{eq:cancel} and \eqref{eq:poisson}.
The raising derivatives commute, so this cancels the displayed term
exactly. Retaining the matching degrees in \eqref{eq:hess} gives
\eqref{eq:block}.
\end{proof}

\section{Curvature at high Hermite degree}\label{sec:limit}

Whiten the two Gaussian variables in a way that keeps the hidden coordinate
distinguished. Let $t=C_{yy}$, $r=C_{xy}/t$, $s=\delta/t$. Then
$\xi=(x-r y)/\sqrt s$ and $\eta=y/\sqrt t$ are independent standard
normals. In $\mathcal C_n$ use the orthonormal states
\[
 |k;n\rangle=\frac{\mathrm{He}_k(\xi)\,\mathrm{He}_{n-k}(\eta)}
                      {\sqrt{k!\,(n-k)!}}, \qquad 0\le k\le n ,
\]
where $\mathrm{He}$ are the probabilists' Hermite polynomials. Identify any
fixed finitely supported vector $f=(f_k)$ with
$\sum_k f_k |k;n\rangle$ for $n$ large. On the index $k$ use the ladder
operators $\ann|k\rangle=\sqrt k\,|k-1\rangle$,
$\cre|k\rangle=\sqrt{k+1}\,|k+1\rangle$, and $\num=\cre\ann$.
\begin{proposition}[Fixed-transverse-excitation limit]\label{prop:limit}
For each such $f$,
\begin{equation}
 \lim_{n\to\infty}\frac{H_n(f)}n=\ip{f}{Tf},\qquad
 T=\frac{(1+2j^2)\num-j^2(\ann^2+(\cre)^2)}{\delta}.
 \label{eq:T}
\end{equation}
\end{proposition}
\begin{proof}
Put $p_0=1/\sqrt s$, $u=-r/\sqrt s$, $v=1/\sqrt t$, $z_0=c\sqrt s$,
$\lambda=v^2$ and $\gamma=p_0^2+u^2$. The Lyapunov equation gives
$d=\lambda-z_0u$, $U=\lambda+z_0^2$, $u+z_0=jp_0$. In fact
$N=z_0\xi-v\eta$. On degree $n$, in the above identification,
\[
 D_x=p_0\ann,\qquad D_y=u\ann+v\sqrt{n-\num}.
\]
These expressions map to degree $n-1$. Their adjoints from $n$ to $n+1$
are $p_0\cre$ and $u\cre+v\sqrt{n+1-\num}$. The transformed OU generator
has the exact tridiagonal action
\begin{align*}
 L|k;n\rangle={}&[-\gamma k-\lambda(n-k)]|k;n\rangle\\
 &+z_0 v\sqrt{(k+1)(n-k)}\,|k+1;n\rangle\\
 &-v(2u+z_0)\sqrt{k(n-k+1)}\,|k-1;n\rangle .
\end{align*}
Taylor expansion of these square roots on any fixed support gives
\[
 L_n=-\lambda nI+\sqrt n\, B+D+O(n^{-1/2}),\quad
 B=z_0v\cre-v(2u+z_0)\ann,\quad D=(\lambda-\gamma)\num .
\]
Also $D_y^*=v\sqrt n I+u\cre+v(I-\num)/(2\sqrt n)+O(n^{-3/2})$.
All remainder statements here hold on fixed support and not in operator
norm on the full changing space.

Use these expressions in \eqref{eq:poisson}, writing
\begin{align*}
 Q_0&=u\cre+(B^*-B)/v,\\
 Q_1&=-v(d/\lambda+1/2)I-(v/2)\num\\
    &\hspace{9mm}+(u/\lambda)(B^*\cre-\cre B)
             +(v/\lambda^2)B^*(B^*-B).
\end{align*}
Inserting $q_{\rm app}=\sqrt n\,vf+Q_0f+n^{-1/2}Q_1f$ in
$L_{n+1}^R q_{\rm app}+bD_x^*f-D_y^*(d+L_n)f$ cancels the
$n^{3/2},n,\sqrt n$ coefficients in that order. Each residual involves at
most a fixed number of neighboring indices, so its norm is $O(1)$.
This is enough even for nonnormal $A$: for $w\in\mathcal C_{n+1}$ the
Gaussian gradient bound and the OU Dirichlet identity give
\[
 \ip{w}{-L^R w}=\|\grad w\|^2\ge
 (n+1)\|w\|^2/\|C\|.
\]
In standard Gaussian variables the sum of the squared lowering norms is $(n+1)\|w\|^2$. By Cauchy--Schwarz, $\|(L^R_{n+1})^{-1}\|\le\|C\|/(n+1)$ on the whole block, not just the support of $f$. Hence $\|q-q_{\rm app}\|=O(n^{-1})$. Pairing the solution error with $N_+L_nf=O(n^{3/2})$ produces only $O(n^{-1/2})$ error after division by $n$. No expansion of a nonnormal inverse on the entire block is being
used.

For clarity, here is the coefficient collection in \eqref{eq:block}.
With multiplication operators represented on the $k$ index, put
\begin{align*}
 P_1&=v[(2z_0+u)\cre-u\ann],&
 P_2&=[u(2z_0+u)+\lambda]\num,\\
 J_3&=-2v\lambda I,& J_2&=2\lambda z_0\cre+2vB,\\
 J_1&=2vD-2z_0\cre B-\lambda v(I-\num).
\end{align*}
Here $W_+D_y=-\lambda nI+\sqrt n\,P_1+P_2+O(n^{-1/2})$ on fixed support, and $J_3,J_2,J_1$ are the coefficients of $n^{3/2},n,\sqrt n$ in
$-2N_+ L_n$. The order-$n^2$ term in the quadratic form is
$2\lambda^2 I+J_3^*vI=0$. At order $n^{3/2}$ the matrix is
\[
 -\lambda(B+B^*)-\lambda B-\lambda P_1^*+J_3^*Q_0+J_2^*vI ;
\]
its symmetric part vanishes by the formulas above. At order $n$ the
direct and density matrices before symmetrizing are respectively
\begin{align*}
 &-3\lambda D+B^*B+P_1^* B-\lambda P_2+\lambda(U-3d)I,\\
 &J_3^*Q_1+J_2^*Q_0+J_1^*vI .
\end{align*}
Using $\ann\cre=\num+I$, their symmetric sum reduces to
$v^2[p_0^2+2(u+z_0)^2]\num-v^2(u+z_0)^2(\ann^2+(\cre)^2)$.
Since $p_0^2v^2=1/\delta$ and $u+z_0=jp_0$, this proves
\eqref{eq:T}.
\end{proof}

\subsection{Strict signs and finite perturbations}
For $j\ne0$ choose
\[
 f=|0\rangle+\kappa|2\rangle,\qquad
 \kappa=\frac{j^2}{\sqrt2(1+2j^2)}.
\]
The $\num$ term has expectation $2\kappa^2$ and
$\ann^2+(\cre)^2$ has expectation $2\sqrt2\,\kappa$, before normalization.
Consequently
\begin{equation}
 \frac{\ip{f}{Tf}}{\|f\|^2}
 =-\frac{j^4}{\delta(1+2j^2)(1+\kappa^2)}<0. \label{eq:trial}
\end{equation}
In contrast, $|1\rangle$ has expectation $(1+2j^2)/\delta>0$.
Both tangent polynomials have even \emph{total} parity whenever $n$ is
even, regardless of the transverse label $k$.

Figure~\ref{fig:trial} isolates the mixing term: adding a small amount
of the second excitation can lower the quadratic form even though neither
pure mode has negative expectation.

\begin{figure}[htbp]
\centering\includegraphics[width=.98\linewidth]{figures/signed-trial.pdf}
\platecaption{\textbf{Why two modes suffice.} Put
$f_u=|0\rangle+u\kappa|2\rangle$.
The scaled, \emph{unnormalized} limiting form
$\delta(1+2j^2)\langle f_u,Tf_u\rangle/j^4=u(u-2)$
is negative for $0<u<2$ whenever $j\ne0$.
The marked trial has $u=1$; the positive direction $|1\rangle$ is separate.
The mixing weight $u$ is not the physical amplitude $\eps$.
Panel B gives the order of choices used below; it does not supply a numerical
cutoff or an entropy gap.}\label{fig:trial}
\end{figure}

\begin{proof}[Completion of the proof of Theorem~\ref{thm:main}]
Choose any finite number of distinct sufficiently large even degrees.
By Proposition~\ref{prop:limit} and \eqref{eq:trial}, each contains a
negative direction. By Lemma~\ref{lem:block} their Gram matrix for
$\HH$ is diagonal negative definite. A positive direction occurs in a
further sufficiently large even degree by the same limit.

Let $\chi_R(X)=\chi(X/R)$, with $\chi$ smooth, even, equal to one on the
unit ball and zero outside the ball of radius two. For each of the chosen
polynomials $P$, $\phi_R=\chi_RP$ converges to $P$ in the Gaussian
$L^2$ norms of every fixed number of derivatives multiplied by any fixed
polynomial weight. This follows by the product rule, the bounds
$\|\partial^\nu\chi_R\|_\infty=O(R^{-|\nu|})$, and Gaussian tail
integrability. In particular $g_{\phi_R}\to g_P$ in $L^2$ and these sources
are centered because each is a sum of derivative adjoints.
The mean-zero inverse of $L^R$ is bounded by Poincar\'e and coercivity,
so $q_{\phi_R}\to q_P$ in $L^2$. Every other factor in
\eqref{eq:hess} converges by the same weighted bounds. Polarization now
gives entrywise, hence operator-norm, convergence on the chosen finite span. Its negative Gram matrix has a spectral gap to zero. One common finite $R$ retains negative definiteness and the strict positive sign on the additional trial, although the cutoffs need no longer be orthogonal.

Fix that $R$. Lemma~\ref{lem:norm} gives an exactly normalized
multiparameter family. Its quadratic Taylor form is precisely
\eqref{eq:hess} restricted to these compact tangents, by applying
Proposition~\ref{prop:h} on straight parameter lines. Along each chosen
negative (respectively positive) line the remainder $o(\eps^2)$ is
smaller than half the magnitude of the quadratic term for all sufficiently
small nonzero $\eps$, with the chosen cutoff held fixed.
The resulting finite physical diffusions preserve both kernels by
Section~\ref{sec:family}. Since the number of negative directions was
arbitrary, the asserted index follows. Section~\ref{sec:gauss} identifies
the comparison value.
\end{proof}

The quadratic oscillator also gives a useful one-sided spectral bound.
Write $X_o=(\ann+\cre)/\sqrt2$,
$P_o=(\ann-\cre)/(i\sqrt2)$. Then
$2\delta T=X_o^2+(1+4j^2)P_o^2-(1+2j^2)I$. A dilation of the harmonic
oscillator gives bottom
\[
 e_*=\frac{\sqrt{1+4j^2}-1-2j^2}{2\delta}.
\]
Finite Hermite truncations of its dilated Gaussian ground state converge in
quadratic-form norm (the Hermite coefficients decay geometrically up to a
polynomial factor). Testing each fixed truncation first shows that
$\limsup_n \lambda_{\min}(H_n)/n\le e_*$. This is not a matching lower
bound: Proposition~\ref{prop:limit} does not control trial states whose
transverse support grows with $n$. Nor does infinite negative index imply
unbounded entropy decrease, since the admissible amplitude depends on the
finite set of tangents and its cutoff.

\section{What the signs mean in a two-pole experiment}\label{sec:example}

For \eqref{eq:bench} take $a=b=d=1$, $c=1/2$. Then
\[
 C=\begin{pmatrix}5/2&3/2\\3/2&7/4\end{pmatrix},\quad
 j=-1/4,\quad\delta=17/8,\quad\sg=1/8 .
\]
Multiplication of $\ee^T(sI+A)^{-1}$ by $C\ee$ and $\ee$ gives exactly
\eqref{eq:bench}. The limiting operator is
$T=(9/17)\num-(\ann^2+(\cre)^2)/34$. The simple trial
\eqref{eq:trial} has limiting normalized slope $-18/11033$.

\paragraph{Exact polynomial tests.}
Set $w=x-6y/7$. Its variance is $17/14$ and it is independent of $y$,
of variance $7/4$. Denote by $H_k(u;v)$ the Wick power defined by
$\exp(tu-vt^2/2)=\sum_{k\ge0}H_k(u;v)t^k/k!$. Set
$B_{k,n}=H_k(w;17/14)H_{n-k}(y;7/4)$. Two short exact tangents are
\begin{align*}
 P_{48}&=B_{0,48}+\tfrac74 B_{1,48}+\tfrac72 B_{2,48},\\
 P_{64}&=B_{0,64}+\tfrac74 B_{1,64}+\tfrac92 B_{2,64}.
\end{align*}
Table~\ref{tab:signs} gives strict rational bounds. There is also a
lower-degree rational test in degree 20, with the 21 coefficients and the
exact fractions in the supplement. Run \texttt{python3 -B supplement/check.py} for the exact controls; \texttt{python3 -B figures/make.py -{}-check} separately regenerates the figures and checks their data.
These are signs of the polynomial quadratic coefficient, not estimates of a finite entropy gap.

\begin{table}[ht]
\centering
\begin{tabular}{rrr}
\toprule
Total degree & $\HH(P)/\E P^2$ (rounded) & Strict upper bound\\
\midrule
20 & $-0.005241895$ & $-1/200$\\
48 & $-0.006774843$ & $-3/500$\\
64 & $-0.040333147$ & $-1/25$\\
\bottomrule
\end{tabular}
\caption{Polynomial curvature, before taking a compact cutoff. The bounds
are certified by rational arithmetic; the values in the middle column
are rounded for readability.}\label{tab:signs}
\end{table}

For reproducibility, multiplication by $w$ maps its Wick power $H_i$ to
$H_{i+1}+i(17/14)H_{i-1}$, and differentiation to $iH_{i-1}$.
The analogous formulas in $y$ use $7/4$. In these coordinates
$D_x=\partial_w$ and $D_y=\partial_y|_w-(6/7)\partial_w$.
Gram weights are $k!(n-k)!(17/14)^k(7/4)^{n-k}$.
These rules give rational matrices for \eqref{eq:poisson}. Solve its
degree-$n+1$ tridiagonal system, check the residual vector exactly, and
evaluate the six pairings in \eqref{eq:hess}. This procedure yields the
bounds in the table. A direct expansion of the It\^o drift and its
physical divergence provides a separate check on the normalization terms
for mixed degrees.

\paragraph{Why low-degree tests can mislead.}
The quadratic shear $h=\sqrt{1-10\theta^2}\,z+\theta(x^2-5/2)$ preserves
the same kernels but increases production for $0<|\theta|\le0.1$. Indeed the
auxiliary drift is $(-x+y,x/2-y)$ and the diffusion entries are
$1,2\theta x,1-10\theta^2+4\theta^2x^2$. The first- and second-moment equations
give the covariance above and $\E h_x=0$; the linear auxiliary drift propagates this covariance at every lag. For a bounded input $\tau f$, the auxiliary mean satisfies $m'=-Am+\tau f(1,2\theta m_x)^T$, $m(0)=0$. On each finite time interval the integral equation gives $m_x=O(\tau)$ by Gronwall's inequality. Thus the additional forcing term is $O(\tau^2)$ and the linear response is $R$, without any boundedness assumption on $h_x=2\theta x$. The generator preserves
polynomial degree filtrations. Solving its stationary equations on degrees
three and four and substituting in
$\sigma=\E[( -x+y)^2+
 (x/2-y-2\theta(x(-x+y)+1))^2/(1-10\theta^2)]-2$
gives
\[
 \sigma-\tfrac18=
 \frac{\theta^2(683776\theta^4+2750\theta^2+1267)}
      {4(1-10\theta^2)(7-78\theta^2)(17-128\theta^2)}>0
\]
for $0<|\theta|\le0.1$. On this branch the quartic Lyapunov function
$(x^2+2y^2)^2$ has degree-four drift bounded above by
$[-2(2-\sqrt2)+48\theta^2](x^2+2y^2)^2$; lower-degree terms can be
absorbed. Thus the moment calculation is made inside a stationary
finite-moment regime, not continued through a pole. This shear is an
illustration, not the compact family used in the proof. The universal
negative trial is not a uniform low-degree prescription either: for
$(a,b,c,d)=(1,1,0.9,1)$ the trial in \eqref{eq:trial} still has positive
computed $H_n/(n\|f\|^2)$ at $n=1000$, despite its negative limit.

Figure~\ref{fig:degrees} compares that fixed trial with the one
for the benchmark. Its sign need not match those of other vectors at the
same degree, such as the rational witnesses in Table~\ref{tab:signs}.

\begin{figure}[htbp]
\centering\includegraphics[width=.98\linewidth]{figures/finite-degree.pdf}
\platecaption{\textbf{A negative limit need not appear at moderate degree.}
Filled markers show numerical evaluations of the specific vector in
\eqref{eq:trial}, with $a=b=d=1$ and the indicated $c$; they are not
block minima. Open markers are the analytic limiting values:
$-18/11033$ for $c=1/2$ and approximately $-6.20\times10^{-7}$ for
$c=9/10$ (visually indistinguishable from zero on this scale).
Degrees are shown as discrete categories. The ordinate is normalized
polynomial curvature, not a finite-amplitude entropy decrease.}\label{fig:degrees}
\end{figure}

\paragraph{A boundary imposed by affine observed drift.}
At the same example, any cheaper regular unit-diffusion model must have
\emph{nonaffine} microscopic observed drift. To see this, let $u=F_1$,
write $P_t$ for the stationary semigroup, and suppose the requisite derivatives
through $K'''(0+), R''(0+)$ exist in the semigroup pairings below,
the coordinate and iterated generator terms belong to their $L^2$ domains,
and stationary integrations by parts have vanishing boundary terms. For
$Y=(x,u)$ centered in stationarity, let $K_Y(t)=\E[Y_tY_0^T]$. Then
\begin{equation}
 K_Y(t)=
 \begin{pmatrix}K&-K'-2R\\ K'&-K''-2R'\end{pmatrix}(t).
 \label{eq:jet}
\end{equation}
Indeed $Lx=u$ and $L^Rx=-u+2\partial_x\log\rho$. The response to the
calibrated impulse is $R=\E[\partial_x P_tx]=-\E[(P_t x)\partial_x\log\rho]$.
Differentiating the left endpoint through $P_t$ and the right endpoint
through its stationary adjoint proves \eqref{eq:jet}. With $Z=(x,x+u)$
this gives $\E ZZ^T=C$ and
\[
 K_Z'(0+)=\begin{pmatrix}-1&1/4\\-1/4&-1\end{pmatrix},\qquad
 -\sym K_Z'(0+)=I .
\]
If $u$ is affine in the physical state, write $Z=H X+\mathrm{constant}$.
Stationarity applied to $ZZ^T$ gives $HH^T=I$. For $v=F-\grad\log\rho$,
integration by parts gives $\E[(Hv)Z^T]=K_Z'(0+)+HH^T=:J$.
First project onto the orthonormal rows of $H$, then regress on $Z$ to find
$\sigma\ge\E |Hv|^2\ge\tr(JC^{-1}J^T)=1/8$.
Without the affine condition the same regression on the first current
component still gives a floor. Specifically
$\E(v_1x)=0$, $\E(v_1u)=-K''(0+)-R'(0+)=1/4$,
$\E u^2=5/4$ and $\E ux=-1$. The mixed moment $\E(F_1v_1)=1/4$ is the Harada--Sasa component heat rate into the measured bath~\cite{haradasasa}: integration by parts gives $\E(F_1v_1)=\E(F_1^2+\partial_x F_1)$ in these units. It exceeds even the Gaussian reference's total $1/8$. It is the regression of the current, not this component heat alone, that bounds total entropy production. Regressing against $u$ after its linear
projection on $x$ has been subtracted gives the lower bound
$(1/4)^2/[5/4-1/(5/2)]=5/68$. We do not identify the sharp nonlinear
value between this bound and the strict upper bound $1/8$ in the regular
class.

\section{Scope}
The ordering of choices matters: fix a finite degree, then a finite
cutoff radius, then a sufficiently small nonzero amplitude. There is no
quantitative neighborhood in these arguments that is uniform in the
current or the degree. In particular no finite cutoff, amplitude window,
or magnitude of improvement is numerically certified here. The negative
curvature concerns scalar covariance and calibrated \emph{linear}
response, not full trajectory statistics. For example, the variational
bound of Aguilera, Ito and Kolchinsky~\cite{aguilera} uses a reverse-path
reference law; fixing our two kernels does not fix that law. The proof is
specific to two physical coordinates and gives no conclusion for data
whose minimal joint realization has dimension three or greater.

\section*{AI disclosure}
This contribution contains a mix of human-written and AI-generated text.
Mark Gladden directed the research at EQP AI, selected the problems,
substantially developed performant research and validation methods, and
oversaw the work. OpenAI GPT-6.1 Sol and Astra assisted with mathematical derivations, literature analysis and computational checks. Astra 6.2 assisted with manuscript preparation, figures and editorial review.
The results are presented with written proofs. No human proof verification
or formalization is claimed.

\end{document}